\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{float,graphicx}
\usepackage[font=small,labelfont={bf},labelsep=period]{caption}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[left=1.04in,right=1.04in,top=0.86in,bottom=0.83in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={What a cooling transient can reveal about hidden dissipation},pdfauthor={Mark Gladden - Astra 6.2},pdfsubject={Identifiability and statistical limits in partially observed linear diffusions}}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathsf P}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\trans}{^{\mathsf T}}
\newcommand{\invtrans}{^{-\mathsf T}}
\newcommand{\dd}{\,\mathrm d}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title{What a cooling transient can reveal about hidden dissipation}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\makeatletter
\begin{center}
{\LARGE\@title\par}\vspace{.72em}
{\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
\end{center}\vspace{.35em}
\makeatother
\begin{abstract}
In minimal overdamped Langevin networks, a known stationary equivalence class can match equilibrium fluctuations and force response at arbitrarily large entropy rates. We study a different experiment: one calibrated temperature step at fixed drift. We fix the reference, its order, its collocated ports and the isotropic unit-temperature diffusion, with every state even under time reversal. In this class the exact unforced two-time output covariance on any positive horizon identifies the hidden covariance deformation. After cooling, however, the whole future record can be generated from one latent Gaussian draw by a parameter-independent channel, even with well-posed causal port-force feedback. On each nonzero deformation ray the latent covariance stays nonsingular at a simple pole of the stationary entropy rate. On a known shell of distances to the pole differing by a factor of two, estimating that rate to fixed relative error below one third with success probability at least three quarters requires and permits a number of independent episodes of order the squared rate. With finitely many episodes, coverage of any almost surely finite upper confidence bound tends to zero at the pole. A three-state example gives explicit constants. In a five-state observable example, no unforced one-time marginal distinguishes the deformation from the reference under any positive deterministic temperature schedule of bounded variation.
\end{abstract}

\section{Why count cooling episodes?}\label{sec:intro}
Suppose a probe can push on the first coordinate of a thermal network and record the displacement of that same coordinate. Two three-coordinate networks with independent bath noises of the same calibrated strength can give the probe the very same stationary time series in law. They can also give the same response to every force through that port. This remains true if the next force depends on what the probe has just seen. Yet one network can be at equilibrium while the other produces entropy at a rate of $64$ Boltzmann constants per unit time. Each mode can be excited and observed. There is no isolated subsystem to remove. The matrices for this example appear in Section~\ref{sec:chain}.

Now cool every bath once. Fluctuations from the hotter stationary preparation decay into those sustained by the colder bath. The dependence of this transient on the hidden network is the subject of the paper. There are two distinct questions. Would exact knowledge of the law tell the networks apart? If so, how many independent preparations would one need to estimate the entropy production with a prescribed relative accuracy?

The answers differ because the {\em same} matrix enters the two questions in different ways. In the transient covariance, a hidden covariance $C$ is sampled bilinearly against known rows determined by the reference drift and the measured ports. Observability makes the resulting two-time measurements injective. In a single cooling experiment all dependence on $C$ can, at the level of laws, be carried by {\em one} draw from $N(0,C)$. As entropy production diverges, these Gaussian laws converge to another nonsingular Gaussian law. Longer observation of the same draw and replication of that draw have different statistical costs.

Figure~\ref{fig:experiments} separates the two questions. In the upper lane, one knows the covariance law. In the lower lane, one sees a realization of the process, not its law.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/two-experiments.pdf}
\caption{Two levels of observation (schematic). Paired-time covariances identify the model on any positive horizon. For a cooling step, the law of one episode can instead be generated from a single hidden Gaussian draw and independent reference noise. Extending that episode does not supply another independent draw.}
\label{fig:experiments}
\end{figure}

We first rederive the stationary equivalence class and discuss its force interventions (Section~\ref{sec:class}). Its covariance description is known background. Sections~\ref{sec:step} and \ref{sec:channel} derive the transient inverse and the Gaussian channel. Section~\ref{sec:boundary} shows why the entropy pole has positive residue on every nonzero ray and translates this fact into local estimation and uniform confidence results. Sections~\ref{sec:chain} and \ref{sec:five} give exact examples on opposite sides of a second distinction: a single variance can suffice on one ray but all one-time marginals can be blind on another.

\paragraph{Relation to earlier results.}
Van der Schaft and Willems~\cite[Theorem 2]{vdSW} parameterized minimal stochastic covariance realizations through a Lyapunov inequality and an output-covariance constraint. We use this mechanism with a fixed physical noise metric and a force input that is the transpose of the observation. Their treatment of symmetries~\cite{sym} also allows time reversal with signed state parities. Every state here is even. The stationary current formula we use is standard for Ornstein--Uhlenbeck processes~\cite{GL}. Harada and Sasa~\cite{HS} relate coordinate-resolved response violations to dissipation. A partial set of ports need not account for currents in the other coordinates. Lucente et al.~\cite{Lucente} distinguish passive Gaussian observations from response data and discuss varying noise intensities, including the ambiguity left by comparing stationary uniform-temperature rescalings. Busiello, Ciarchi and Di Terlizzi~\cite{Busiello} analyze what eliminating hidden bath variables loses. Equal-time equilibrium-like statistics and temporal diagnostics are also distinguished by Pal and Gupta~\cite{Pal}.

Ralsin's preprints~\cite{RalsinGeometry,RalsinFDR} give the same stationary characterization, including the dimension, entropy range, boundary covariance and divergence (first preprint, Lemmas 1--2 and Theorem 3); the second preprint's Theorem 3 gives sign-indefiniteness. We rederive these stationary facts for the statistical analysis, without claiming them or the stationary three-site chain as independent contributions. The first preprint's Theorem 6 also identifies the model from exact two-time data after a global {\em confinement} switch: its drift is shifted while physical noise is fixed. Here a global {\em temperature} switch changes the diffusion with the drift fixed; the resulting one-draw information ceiling and its matching local episode cost are the focus. 

Temperature response is well established~\cite{Falasco}; identification from nonstationary repeated samples goes back at least to Goodrich and Caines~\cite{GC}. Ensemble observability treats the difference between observing trajectories and observing separate time marginals~\cite{Zeng}. Hennig~\cite[Section 3, Lemma 3.5]{Hennig} shows why growing within-group data with a fixed number of Gaussian random effects cannot consistently estimate their variance. The same distinction between more observations and more independent latent draws is relevant here. We do not propose a new general covariance realization, information inequality or confidence principle. The focus is the explicit temperature-only covariance inverse and common whole-future channel with a singular thermodynamic target, yielding matching local episode bounds and a confidence obstruction in the calibrated model. The last feature matters even if the order and relaxation spectrum are known exactly.

\section{What the stationary force port leaves undetermined}\label{sec:class}
At unit temperature let $K=K\trans>0$ have size $n$, let $B\in\R^{n\times m}$ satisfy $B\trans B=I_m$, and assume
\begin{equation}
 \operatorname{span}\{K^jBv:0\le j<n,\ v\in\R^m\}=\R^n .
 \label{eq:krylov}
\end{equation}
The known reference has drift matrix $K$. A candidate in physical coordinates has the same order, with positive stable drift matrix $A$ and dynamics
\begin{equation}
 \dd X_t=(-AX_t+Bu_t)\dd t+\sqrt{2}\dd W_t,\qquad Y_t=B\trans X_t.
 \label{eq:sde}
\end{equation}
Here $W$ is standard $n$-dimensional Brownian motion, independent of the initial state. Every coordinate has unit mobility and is even under time reversal. Diffusion means half the quadratic variation rate. The candidate must be minimal as a deterministic realization, i.e., $(A,B)$ is controllable and $(B\trans,A)$ observable. The physical diffusion $I$ is fixed, not a parameter one is free to fit. Stable drifts have a unique positive stationary covariance $\widehat C$ solving $A\widehat C+\widehat C A\trans=2I$ at unit temperature. Unforced stationary preparations throughout are centered.

Write the reference impulse response and positive-lag covariance as
\begin{equation}
 R(t)=B\trans e^{-Kt}B,\qquad G(t)=B\trans e^{-Kt}K^{-1}B,\qquad t\ge0.
 \label{eq:RG}
\end{equation}
A compatible candidate has the same two functions, with $A$ replacing $K$ and $\widehat C$ replacing $K^{-1}$. This requires more than the relation $R=-G'$ alone. Extend covariance to negative lags by transpose. The reference has symmetric $G(t)$.

\paragraph{Entropy convention.}
In auxiliary coordinates with unit-temperature diffusion $D>0$, drift matrix $M$, and stationary covariance $C$, put $Q=MC-D$. The Lyapunov equation makes $Q$ skew-symmetric. For the stationary density $p$, the probability current is $j(x)=-QC^{-1}xp(x)$. Thus the all-even stationary entropy production, in units of Boltzmann's constant per unit time, is
\begin{equation}
 \sigma=\int\frac{j\trans D^{-1}j}{p}\dd x
       =\tr(C^{-1}Q\trans D^{-1}Q).
 \label{eq:sigma}
\end{equation}
Under $x\mapsto Sx$, $C,D,Q$ transform by congruence and this trace is unchanged. At uniform temperature $T>0$ the three matrices are multiplied by $T$, also leaving $\sigma$ unchanged. This is the stationary rate at fixed temperature, not the entropy produced while preparing or cooling a sample.

\begin{proposition}[Stationary compatibility]\label{th:class}
Up to orthogonal changes of physical coordinates fixing $B$, the compatible drifts are indexed without duplication by the symmetric matrices $\Delta$ satisfying
\begin{equation}
 \Delta B=\Delta KB=0,\qquad
 D=I+\tfrac12(K\Delta+\Delta K)>0 .
 \label{eq:class}
\end{equation}
Put $C=K^{-1}+\Delta$, $Q=(K\Delta-\Delta K)/2$, and $S=D^{-1/2}$. A representative is $A=SKS^{-1}$ with physical covariance $\widehat C=SCS\trans$. Its entropy is \eqref{eq:sigma}. If $h=n-\rank[B,KB]$, the parameter domain is open in a vector space of dimension $h(h+1)/2$. Only $\Delta=0$ gives zero entropy.
\end{proposition}
\begin{proof}
The equality $KC+CK=2D$ gives the unique solution
\begin{equation}
 C=2\int_0^\infty e^{-Kt}D e^{-Kt}\dd t .
 \label{eq:lyap}
\end{equation}
It is positive. The constraints give $DB=B$, $QB=0$ and $CB=K^{-1}B$. Hence both $S$ and $S^{-1}$ fix $B$. In coordinates with drift $K$ and diffusion $D$, response and covariance agree with \eqref{eq:RG}. Changing variables by $S$ gives unit physical diffusion, preserves both port maps and preserves deterministic minimality.

Conversely, equal impulse responses give equal Markov parameters $B\trans A^jB=B\trans K^jB$ for every $j\ge0$. On controllability vectors define $S(K^jBv)=A^jBv$ and extend linearly. If a linear combination on the left vanishes, all the rows $B\trans A^\ell$ kill the corresponding combination on the right by equality of the Markov parameters. Observability for $A$ makes that combination zero. The reverse argument uses observability for $K$, a consequence of \eqref{eq:krylov} and symmetry. Thus $S$ is well defined and invertible, $SK=AS$, $SB=B$ and $B\trans S=B\trans$. In particular $S$ is unique from its action on the controllability span.

In the reference coordinates the physical covariance becomes $C=S^{-1}\widehat C S\invtrans$ and the diffusion becomes $D=S^{-1}S\invtrans$. Both $S^{-1}$ and $S\invtrans$ fix $B$, whence $DB=B$. Equal stationary covariance functions imply $B\trans e^{-Kt}(C-K^{-1})B=0$ for all $t\ge0$. Differentiation at zero and observability yield $(C-K^{-1})B=0$. Writing $\Delta=C-K^{-1}$ in the Lyapunov equation now gives $D$ from \eqref{eq:class}; $DB=B$ gives $\Delta KB=0$. Since $SDS\trans=I$, $S=O D^{-1/2}$ with $O$ orthogonal and $OB=B$. Orthogonal conjugacy fixing the ports merely left-multiplies the unique similarity by $O$, so does not change $C$ or $\Delta$.

The symmetric $\Delta$ are supported on $(\operatorname{ran}[B,KB])^\perp$, and $D>0$ is open and includes zero deformation. Finally, \eqref{eq:sigma} vanishes exactly when $Q=0$. In that case $\Delta$ commutes with $K$, so $\Delta K^jB=K^j\Delta B=0$ for all $j$. Equation~\eqref{eq:krylov} gives $\Delta=0$.
\end{proof}
To compare this known parameterization with the classical result, factor the positive-lag covariance with state matrix $-K$, output $B\trans$ and input column block $K^{-1}B$. This factorization is minimal: its reachability space is the image under $K^{-1}$ of the span in \eqref{eq:krylov}, and the output pair is observable. The covariance inequality and first annihilation constraint specialize the Lyapunov inequality and covariance equality of \cite[Theorem 2(ii)]{vdSW}, here with strictly positive auxiliary diffusion. The second annihilation constraint records that whitening the diffusion has to preserve the collocated force {\em input} as well as the output.

\paragraph{A direct dimension check.}
For an observable physical realization, differentiation of the stationary covariance shows that the matrix port fluctuation--dissipation relation alone forces
$B\trans e^{-At}\widehat Q B=0$ for all $t\ge0$, where $\widehat Q=A\widehat C-I$. Observability implies $\widehat Q B=0$. A skew matrix supported on a space of dimension at most one is zero. At least two hidden coordinates are therefore needed for nonzero circulation, in agreement with~\cite[Corollary 4]{RalsinGeometry}. For one port ($B=b$) and $n\ge2$, controllability rules out $Kb\in\operatorname{span}(b)$, so $h=n-2$. The example of Section~\ref{sec:chain} attains the resulting three-coordinate minimum. For multiple ports one must still use the full rank test.

\begin{proposition}[Force interventions]\label{th:force}
Starting in their respective unforced stationary states, compatible models give identical output laws under a common well-posed causal force controller through $B$. At unit temperature, adding a fixed smooth visible potential $V(B\trans x)$ preserves the stationary entropy rate of each model and gives the reference visible marginal under the same potential. For this second assertion assume normalizability, nonexplosion and the regularity and confinement needed for the stationary current equation with no flux at infinity.
\end{proposition}
\begin{proof}
Let $Y^0$ be the unforced output. Variation of constants gives the pathwise equation
\begin{equation}
 Y_t=Y_t^0+\int_0^t R(t-s)u_s[Y,\eta]\dd s,
 \label{eq:feedback}
\end{equation}
where $\eta$ is independent randomization with the same law for each model. The unforced centered continuous Gaussian path laws coincide by their covariances. A common unique measurable solution of \eqref{eq:feedback} therefore has a common law. This does not require the force to be small or linear.

The second assertion concerns the invariant law with the fixed potential in place, not the transient after switching it on. Write $y=B\trans x$ and multiply the Gaussian stationary density by $e^{-V(y)}$, then normalize. The added force is $-B\nabla V(y)$. Computing the current of the candidate density cancels this term and leaves the velocity $-\widehat Q\widehat C^{-1}x$. Its flux is divergence free: the Gaussian flux already was, and differentiating the multiplier gives zero by $B\trans\widehat Q=0$. The visible marginal is the common Gaussian visible marginal reweighted by $e^{-V}$.

Complete the columns of $B$ to an orthonormal basis, writing coordinates $(y,z)$. The current matrix has only a hidden block $Q_h$. If the Gaussian conditional law is $z\mid y\sim N(My,H_c)$, the hidden block of $\widehat C^{-1}x$ is $H_c^{-1}(z-My)$ by the Schur complement. The potential does not affect this conditional law. The mean squared velocity is consequently $\tr(Q_hH_c^{-1}Q_h\trans)$ with or without the potential. This is the stationary entropy rate because the physical diffusion is $I$.
\end{proof}

\section{A single global temperature step}\label{sec:step}
Each episode is prepared independently in the unforced stationary state at $T_0>0$, with no recorded prehistory. At time zero the global temperature changes to $T_1>0$. In physical coordinates the diffusion changes from $T_0I$ to $T_1I$ while $A$, mobility, and the two port maps are held fixed. We start with the unforced experiment. Write
\[
 \gamma=T_0-T_1,\qquad F(t)=B\trans e^{-Kt}.
\]
Let $\Gamma_\Delta(t,s)=\E[Y_tY_s\trans]$ after the switch. The subscript zero denotes the reference subjected to the {\em same} switch.

\begin{theorem}[Exact transient inverse]\label{th:inverse}
If $\gamma\ne0$, exact knowledge of $\Gamma_\Delta$ on $[0,L]^2$ for any $L>0$, with $K,B,T_0,T_1$ known, determines $\Delta$ and $\sigma$. More precisely, for $t\ge s\ge0$,
\begin{align}
 \Gamma_\Delta(t,s)
   &=T_1G(t-s)+\gamma F(t)C F(s)\trans,                     \label{eq:step}\\
 \mathcal E(t,s)
   &:=\big(\Gamma_\Delta(t,s)-\Gamma_0(t,s)\big)/\gamma
     =F(t)\Delta F(s)\trans.                                 \label{eq:excess}
\end{align}
Equation~\eqref{eq:excess} also holds for $t<s$. With $W_L=\int_0^L F(t)\trans F(t)\dd t$ one has
\begin{equation}
 \Delta=W_L^{-1}
 \left(\int_0^L\int_0^L F(t)\trans\mathcal E(t,s)F(s)\dd t\dd s\right)W_L^{-1}.
 \label{eq:inverse}
\end{equation}
\end{theorem}
\begin{proof}
At time $s$, covariance in physical coordinates is
$T_1\widehat C+\gamma e^{-As}\widehat C e^{-A\trans s}$. Indeed, the first term is stationary at the new temperature and the second propagates the initial difference under the homogeneous covariance equation. Independence of future Wiener increments gives the later-earlier covariance by left multiplication by $e^{-A(t-s)}$. Projecting both sides onto the port gives the common stationary term and
\[
 B\trans e^{-At}\widehat C e^{-A\trans s} B
   = B\trans e^{-Kt}C e^{-Ks}B
\]
by the similarity of Proposition~\ref{th:class}. This proves \eqref{eq:step}. Subtract the reference and use transpose symmetry to get \eqref{eq:excess}. If $W_L v=0$, then $F(t)v=0$ on $[0,L]$ by continuity. All derivatives at zero vanish, and \eqref{eq:krylov} gives $v=0$. Inserting \eqref{eq:excess} into the integral thus proves \eqref{eq:inverse}.
\end{proof}

There is a finite-time-grid version which does not require differentiation. The span of all rows of $F(t)$ for $t\in[0,L]$ is $\R^n$, by the same argument. Select finitely many times $t_i$ such that the stacked matrix $\mathcal O=(F(t_i))_i$ has full column rank. If $\mathcal E_{\rm grid}$ has $(i,j)$ block $\mathcal E(t_i,t_j)$, then
\begin{equation}
 \Delta=\mathcal O^\dagger\mathcal E_{\rm grid}(\mathcal O^\dagger)\trans,
 \label{eq:grid}
\end{equation}
where $\mathcal O^\dagger$ is a left inverse. Diagonal blocks alone do not yield this formula. Mixed derivatives of \eqref{eq:excess} at the origin equal $(-1)^{i+j} B\trans K^i\Delta K^jB$ at orders $(i,j)$. They vanish if either index is less than two. The first possible term has total order four and it too can vanish. Nothing here guarantees numerical conditioning on a short horizon.

Within deterministic diffusion modulations, changing noise only along the measured coordinates cannot break the equivalence. If, instead, the unit physical diffusion is perturbed by $BM(r)B\trans$ for deterministic symmetric $M$ with admissible total diffusion, then the covariance change from the same stationary initial state is
\[
 2\int_0^{\min(t,s)} R(t-r)M(r)R(s-r)\trans\dd r .
\]
This is common throughout the equivalence class. Also, changing only the fixed stationary temperature from $1$ to $T$ simply changes $G$ to $TG$. Neither port-local modulation nor comparing equilibrated output covariances implements \eqref{eq:excess}.

\section{A channel for the entire cooling record}\label{sec:channel}
Now take $\gamma>0$. The assumption of cooling is essential to the following positive covariance decomposition. Write $\PP_\Delta$ for the unforced law on $C([0,\infty),\R^m)$ with the topology of uniform convergence on compact intervals.

\begin{theorem}[One draw per cooling episode]\label{th:channel}
Let $Y^{\rm st}$ be the reference stationary unforced path at unit temperature. Let $Z_\Delta\sim N(0,C)$ be independent of $Y^{\rm st}$. Then
\begin{equation}
  Y_\Delta(\cdot)\ \overset{\rm law}{=}\
     \sqrt{T_1}\,Y^{\rm st}(\cdot)+\sqrt\gamma\, F(\cdot)Z_\Delta .
 \label{eq:channel}
\end{equation}
In particular, for two compatible deformations with covariances $C,C'$ the entire observation satisfies
\begin{equation}
 \KL(\PP_\Delta\Vert\PP_{\Delta'})
 \le \tfrac12\{\tr(C'^{-1}C)-n-\log\det(C'^{-1}C)\}.        \label{eq:KL}
\end{equation}
The bound also holds for any shorter record and a common well-posed port-force feedback transcript. For $N$ independent preparations the ceiling is $N$ times the right side, including causal choices of a force controller between episodes.
\end{theorem}
\begin{proof}
Both sides of \eqref{eq:channel} are centered Gaussian processes. Independence gives the covariance in \eqref{eq:step} and both have continuous versions. Equality on all finite collections of times, in particular rational times on compact intervals, gives equality of path laws. Conditional on $Z=z$ the right side is generated by translating a fixed stationary process by the known curve $\sqrt\gamma F(\cdot)z$. This is the same Markov kernel for every $\Delta$. Relative entropy contracts under a parameter-independent kernel; the relative entropy of two nonsingular centered Gaussians is the right side of \eqref{eq:KL}. This is ordinary data processing~\cite{CT}, not an assumption of independence between observed time points.

For feedback the physical variation-of-constants equation is still \eqref{eq:feedback}. The transcript is a measurable function of $Y^0$ and independent controller randomness. Observing forces, outputs and controller randomization therefore cannot increase information beyond \eqref{eq:KL}. With both seed and continuous output observed, $Y^0$ can be recovered by subtracting the force convolution, so this feedback transformation with seed loses no information relative to the unforced record and seed. For $N$ preparations start with the product of the $N$ latent Gaussians. Sample the stationary paths and seeds independently of those draws and apply any common controller sequentially using previous transcripts. This is again one parameter-independent kernel, and the relative entropy before the kernel is additive.
\end{proof}
For a differentiable parameterization $C_\theta$, the score of a latent Gaussian draw is
\[
 \tfrac12\{Z\trans C_\theta^{-1}\dot C_\theta C_\theta^{-1}Z
             -\tr(C_\theta^{-1}\dot C_\theta)\}.
\]
It is centered with variance $\frac12\tr(C_\theta^{-1}\dot C_\theta C_\theta^{-1}\dot C_\theta)$. A parameter-independent kernel gives the conditional expectation of the score as observed score: differentiate the expectation of any bounded observed test function against the latent Gaussian density. Gaussian differentiability at positive $C_\theta$ justifies passage under that integral. Conditional expectation contracts its squared norm, whence
\begin{equation}
 \mathcal I_{\rm port}(\theta)
 \le \tfrac12\tr(C_\theta^{-1}\dot C_\theta C_\theta^{-1}\dot C_\theta).
 \label{eq:Fisher}
\end{equation}
The representation is statistical. It does not assert access to a hidden-coordinate measurement of $Z_\Delta$. In particular the inequality can be strict. It does not bound a sequence of further thermal switches within a single observed preparation.

\section{A regular observation law at a singular entropy target}\label{sec:boundary}
The boundary divergence and regularity of the auxiliary covariance are known (Ralsin~\cite[Lemma 2]{RalsinGeometry}). For the statistical bounds we retain explicit quantitative versions below. Fix a known symmetric $E\ne0$ such that $EB=EKB=0$. Write
\[
 \Delta_\theta=\theta E,\quad H=\tfrac12(KE+EK),\quad
 D_\theta=I+\theta H,\quad C_\theta=K^{-1}+\theta E,\quad
 Q_\theta=\tfrac{\theta}{2}(KE-EK).
\]
Write $\PP_\theta=\PP_{\theta E}$ on this ray. We study the endpoint reached as $\theta$ increases from zero. The negative direction is covered by replacing $E$ with $-E$.

\begin{lemma}[Boundary regularity]\label{lem:margin}
The matrix $H$ has eigenvalues of both signs. Consequently the positivity interval of $D_\theta$ has two finite endpoints. For every $\Delta$ satisfying the annihilation constraints and $D\ge0$,
\begin{equation}
 C\ \ge\ C_{\min}:=2\int_0^\infty e^{-Kt}BB\trans e^{-Kt}\dd t>0 .
 \label{eq:min}
\end{equation}
\end{lemma}
\begin{proof}
In the decomposition into $\operatorname{ran} B$ and its orthogonal complement, $DB=B$ and symmetry give $D=I_m\oplus D_h$. Thus $D\ge BB\trans$. Insert this into \eqref{eq:lyap}; a vector in the null space of $C_{\min}$ would satisfy $B\trans e^{-Kt}v=0$ for all $t$, contradicting observability. This argument does not need $D$ invertible.

The Lyapunov equation $KE+EK=2H$ likewise gives $E=2\int_0^\infty e^{-Kt}H e^{-Kt}\dd t$. If $H\ge0$, then $B\trans E B=0$ makes $H^{1/2}e^{-Kt}B=0$ for every $t$. Differentiation and \eqref{eq:krylov} imply $H=0$, then $E=0$. Applying the same reasoning to $-H$ rules out $H\le0$. The positive endpoint is $\theta_*=-1/\lambda_{\min}(H)$ and the negative endpoint is $-1/\lambda_{\max}(H)$.
\end{proof}

\begin{theorem}[Simple entropy pole]\label{th:pole}
Let $P$ be orthogonal projection onto $\ker D_{\theta_*}$ and let an asterisk denote evaluation of the auxiliary matrices at $\theta_*$. As $\delta=\theta_*-\theta$ decreases to zero,
\begin{equation}
 \sigma(\theta_*-\delta)=\frac{a}{\delta}+O(1),\qquad
 a=\theta_*\,\tr(C_*^{-1}Q_* \trans P Q_*)>0 .             \label{eq:pole}
\end{equation}
The entropy range over stationary compatible minimal networks is $\{0\}$ if $h=0$ and $[0,\infty)$ otherwise.
\end{theorem}
\begin{proof}
On $\operatorname{ran}P$ the eigenvalue of $D_\theta$ is $\delta/\theta_*$. On its orthogonal complement all eigenvalues are bounded away from zero near the endpoint. Hence $D_\theta^{-1}=(\theta_*/\delta)P+O(1)$, even if the extremal eigenvalue is multiple. The remaining factors in \eqref{eq:sigma} are smooth by \eqref{eq:min}. The trace multiplying $\theta_*$ is $\|P Q_* C_*^{-1/2}\|_{\rm F}^2$. If $v\ne0$ is in the null space of $D_*$, then $Q_*v\ne0$ since otherwise $KC_*v=(D_*+Q_*)v=0$. Thus $Q_*P\ne0$ and skew-symmetry gives $PQ_*\ne0$. This proves \eqref{eq:pole}. When $h>0$, there is a nonzero ray and the entropy is continuous along the interval from zero to its excluded positive endpoint. Its value at zero is zero and its limit is infinity, giving the whole range by continuity. The case $h=0$ follows from Proposition~\ref{th:class}.
\end{proof}
It is the auxiliary diffusion that loses rank. Each interior physical network still has diffusion $I$ at unit temperature, but its hidden drift coefficients need not stay bounded. There is no endpoint device. The boundary covariance $C_*>0$ defines a limiting {\em statistical} experiment through \eqref{eq:channel}.

\begin{theorem}[Local number of episodes]\label{th:episodes}
Fix a known nonzero admissible ray, a fixed cooling step and relative tolerance $0<\rho<1/3$. Let $N_\varepsilon$ be the smallest number of independent episodes sufficient for an estimator satisfying
\[
 \inf_{\delta\in[\varepsilon,2\varepsilon]}
 \PP_{\theta_*-\delta}\big\{
  |\widehat\sigma-\sigma(\theta_*-\delta)|\le\rho\,\sigma(\theta_*-\delta)
 \big\}\ge3/4.
\]
The shell and the ray may be known to the estimator. As $\varepsilon\downarrow0$,
\begin{equation}
 N_\varepsilon=\Theta(\varepsilon^{-2}).
 \label{eq:rate}
\end{equation}
Equivalently the order is $\Theta(\sigma^2)$ on that shell. The lower bound holds with the entire future and arbitrary common well-posed force feedback. The upper bound uses an unforced fixed finite collection of times in any chosen positive horizon. Constants depend on the experiment, the ray, the tolerance and, for the upper bound, the chosen times.
\end{theorem}
\begin{proof}
Compare distances $2\varepsilon$ and $\varepsilon$. Their ratio of entropies, larger to smaller, tends to two by \eqref{eq:pole}. For small enough $\varepsilon$ the two intervals of relative radius $\rho$ are disjoint. A threshold between them turns the estimator into a test with each error at most $1/4$. Thus the total variation distance of the transcript laws is at least $1/2$ and Pinsker's inequality forces their relative entropy to be at least $1/2$. On the other hand the latent covariances differ by $\varepsilon E$ and both are bounded below by $C_{\min}$. The eigenvalues of the relative covariance $C'^{-1/2}C C'^{-1/2}$ are $1+O(\varepsilon)$. Since $x-1-\log x=O((x-1)^2)$ uniformly near one, \eqref{eq:KL} bounds the transcript divergence by $N O(\varepsilon^2)$. This proves the lower bound.

Choose a grid as in \eqref{eq:grid}. Since $\mathcal O$ has a left inverse and $E\ne0$, the symmetric $\mathcal O E\mathcal O\trans$ is nonzero. Choose a fixed vector $w$ such that $\beta=\gamma w\trans\mathcal O E\mathcal O\trans w\ne0$. For each episode let $X$ be the scalar combination $w\trans(Y_{t_i})_i$. Its variance is $v_\theta=v_0+\theta\beta$ by \eqref{eq:step}. This variance is bounded near the endpoint, and is positive there because $w\trans\mathcal O\ne0$ and $\gamma C_*>0$. The estimator $(N^{-1}\sum_{k=1}^N X_k^2-v_0)/\beta$ has mean $\theta$ and variance $2v_\theta^2/(N\beta^2)$. Project it onto the known parameter interval of the shell, obtaining $\widehat\theta$. Projection cannot increase its distance from the true $\theta$. For any fixed $c>0$, Chebyshev gives $|\widehat\theta-\theta|\le c\varepsilon$ with probability at least $3/4$ uniformly on the shell for $N$ a sufficiently large constant times $\varepsilon^{-2}$.

Set $\widehat\delta=\theta_*-\widehat\theta\in[\varepsilon,2\varepsilon]$ and $\widehat\sigma=\sigma(\widehat\theta)$. Write $\sigma(\theta_*-\delta)=(a/\delta)(1+O(\delta))$. On the shell, with $|\widehat\delta-\delta|\le c\varepsilon$, the ratio of estimated to true entropy is $(\delta/\widehat\delta)(1+O(\varepsilon))$ uniformly, and $|\delta/\widehat\delta-1|\le c$. Take $c$ smaller than $\rho/2$ and then $\varepsilon$ small enough. This proves the upper bound. It is a probability bound for a clipped estimator, not a mean-squared-error assertion for a reciprocal evaluated at an unrestricted sample estimate.
\end{proof}

\begin{theorem}[Uniform confidence obstruction]\label{th:confidence}
Fix a common protocol for $N<\infty$ cooling episodes as in Theorem~\ref{th:channel}. Write $\PP_\theta^{(N)}$ for the transcript law and $\PP_*^{(N)}$ for the law obtained by using the same channel with $N$ independent $N(0,C_*)$ inputs. Now let $U$ be any measurable proposed upper endpoint for the stationary entropy, allowing $+\infty$. If $U$ is almost surely finite at even one interior model on the ray, then
\begin{equation}
 \lim_{\theta\uparrow\theta_*}\PP_\theta^{(N)}\{U\ge\sigma(\theta)\}=0 .
 \label{eq:noucb}
\end{equation}
Conversely, upper coverage at least $1-\alpha$ uniformly on the ray requires $\PP_*^{(N)}(U=+\infty)\ge1-\alpha$ under the limiting observation law.
\end{theorem}
\begin{proof}
The nonsingular latent $N(0,C_\theta)$ laws converge in total variation to $N(0,C_*)$, for example by their relative entropy and Pinsker. This remains true for the finite product and after the common observation kernel, including sequential force choices. All the latent products, including the limit, are mutually absolutely continuous. Equivalence survives the kernel: zero output probability means the nonnegative conditional probability of the event vanishes almost everywhere for one latent law, hence for all. Thus finiteness at one interior parameter implies finiteness under $\PP_*^{(N)}$. Finally
\[
 \PP_\theta^{(N)}(U\ge\sigma(\theta))
 \le \PP_*^{(N)}(U\ge\sigma(\theta))
     +\|\PP_\theta^{(N)}-\PP_*^{(N)}\|_{\TV}.
\]
As the threshold diverges, the first term tends to $\PP_*^{(N)}(U=+\infty)$.
\end{proof}
The confidence obstruction instantiates the classical nonexistence mechanism of Gleser and Hwang~\cite{GH} and Dufour~\cite[Theorem 3.6 and Corollary 3.7]{Dufour}: a uniformly valid confidence set for an unbounded target must sometimes be unbounded under common-support and limiting-law conditions. The model-specific work here is proving that the whole future cooling record factors through a common kernel with an equivalent nonsingular Gaussian input limit at the thermodynamic pole, and obtaining the matching local episode law. The result concerns a finite number of independent preparations, not one long stationary time series with many imposed cooling steps.

\section{A solvable three-state experiment}\label{sec:chain}
Choose
\begin{equation}
 b=e_1,\quad K=\begin{pmatrix}2&1&0\\1&2&1\\0&1&2\end{pmatrix},
 \qquad \Delta=q e_3e_3\trans .
 \label{eq:chain}
\end{equation}
This is the stationary chain family in Ralsin~\cite[Section IV.A]{RalsinGeometry}, with alternating hidden-coordinate signs and $q=-2\eta$ in that preprint. The stationary formulas and the entropy-$64$ point are included as a worked example, not as a separate novelty claim. The subspace orthogonal to $b,Kb$ is exactly the span of $e_3$, so this is the full class for the reference. In the auxiliary coordinates the matrices are
\begin{align*}
 C_q&=\tfrac14\begin{pmatrix}3&-2&1\\-2&4&-2\\1&-2&3+4q\end{pmatrix},
 & D_q&=\begin{pmatrix}1&0&0\\0&1&q/2\\0&q/2&1+2q\end{pmatrix},
 & Q_q&=\frac q2\begin{pmatrix}0&0&0\\0&0&1\\0&-1&0\end{pmatrix}.
\end{align*}
Let $r=\sqrt{1+2q-q^2/4}$. The positive-definite domain is $4-2\sqrt5<q<4+2\sqrt5$. One may use the triangular whitening
\[
 S=\begin{pmatrix}1&0&0\\0&1&0\\0&-q/(2r)&1/r\end{pmatrix}.
\]
Direct multiplication yields $SD_qS\trans=I$ and
\begin{equation}
 A(q)=\begin{pmatrix}
 2&1&0\\ 1&2+q/2&r\\ -q/(2r)&(1-q^2/4)/r&2-q/2
 \end{pmatrix},
 \qquad
 \sigma(q)=\frac{q^2}{1+2q-q^2/4}.                      \label{eq:chain-sigma}
\end{equation}
For example, the hidden block of $Q_q\trans D_q^{-1}Q_q$ is $q^2/(4r^2)$ times the hidden block of $D_q$. The hidden block of $C_q^{-1}$, by rank-one inversion of $K^{-1}+q e_3e_3\trans$, is the hidden block of $K-q(Ke_3)(Ke_3)\trans/(1+2q)$. Its trace pairing with that of $D_q$ is $4$, proving the displayed rate. Both deterministic minimality determinants are nonzero: the controllability determinant is $1/r$, the observability determinant is $r$, obtained by applying the similarity to the corresponding reference matrices (both determinants one).

At $q=8$, $r=1$, the physical matrices are
\[
 A=\begin{pmatrix}2&1&0\\1&6&1\\-4&-15&-2\end{pmatrix},\quad
 \widehat C=\tfrac14\begin{pmatrix}3&-2&9\\-2&4&-18\\9&-18&115\end{pmatrix},
 \quad \widehat Q=\begin{pmatrix}0&0&0\\0&0&4\\0&-4&0\end{pmatrix}.
\]
The leading principal minors of $\widehat C$ are $3/4,1/2,17/4$. The relation $A\widehat C=I+\widehat Q$ verifies the Lyapunov equation directly. Every $A(q)$ has eigenvalues $2-\sqrt2,2,2+\sqrt2$. The equilibrium point $q=0$ and the point of entropy rate $64$ have exactly the same transfer function
\[
 b\trans(zI+A)^{-1}b=
 \frac{(z+1)(z+3)}{(z+2)(z^2+4z+2)}.
\]
The spectral weights of $b$ at those three eigenvalues are $(1/4,1/2,1/4)$. Writing them as $(w_j)$ and the eigenvalues as $(\lambda_j)$ gives $R(t)=\sum_j w_j e^{-\lambda_j t}$ and $G(t)=\sum_j (w_j/\lambda_j)e^{-\lambda_j t}$ at $t\ge0$. At stationarity this gives $G(0)=3/4$ and $R=-G'$ at positive lag, independently of $q$.

\subsection{Signal and information after cooling}
With the global step, the excess covariance before division by $\gamma$ is
\begin{equation}
 \Gamma_q(t,s)-\Gamma_0(t,s)=\gamma q f(t)f(s),\qquad
 f(t)=\tfrac12 e^{-2t}\big(\cosh(\sqrt2\,t)-1\big).
 \label{eq:ft}
\end{equation}
Indeed $f(t)=e_1\trans e^{-Kt}e_3$, as follows by diagonalizing the chain in \eqref{eq:chain}. Since $f(t)>0$ at every $t>0$, a single exactly known one-time variance identifies $q$ in this example. Since $f(t)=t^2/2+O(t^3)$, its early-time variance excess is $\gamma q t^4/4+O(t^5)$. This real example of a one-time inverse does not replace the two-time hypothesis in Theorem~\ref{th:inverse}.

Write $q_*=4+2\sqrt5$. The Sherman--Morrison identity gives $e_3\trans C_q^{-1}e_3=2/(1+2q)$. The rank-one perturbation changes only one eigenvalue in the latent relative covariance for a pair $(q,q')$. Its value is $r_0=(1+2q)/(1+2q')$ by the determinant lemma. Accordingly
\begin{equation}
 \mathcal I_{\rm port}(q)\le\frac{2}{(1+2q)^2},\qquad
 \KL(\PP_q\Vert\PP_{q'})\le\tfrac12(r_0-1-\log r_0).       \label{eq:rank1info}
\end{equation}
These hold with an infinite record. The denominator in \eqref{eq:chain-sigma} at $q_*-\delta$ is $\sqrt5\,\delta-\delta^2/4$. Thus
\begin{align}
 \sigma(q_*-\delta)&=\frac{c}{\delta}+O(1),
 & c&=\frac{q_*^2}{\sqrt5}=16+\frac{36\sqrt5}{5},           \label{eq:res3}\\
 \sigma'(q)&=\frac{2q(1+q)}{(1+2q-q^2/4)^2}.
\end{align}
For positive $q$ approaching $q_*$, transforming \eqref{eq:rank1info} to the entropy coordinate divides the Fisher ceiling by $\sigma'(q)^2$. Here $c^2/(1+2q_*)^2=16/5$. We obtain
\[
 \mathcal I_{\rm port}(\sigma)\le
 \frac{32}{5\,\sigma^4}\,[1+o(1)] .
\]
For regular locally unbiased estimators the Cram\'er--Rao bound therefore gives variance at least $(5/32)\sigma^4[1+o(1)]/N$. The testing argument does not require unbiasedness. For $q=q_*-\delta$ and $q'=q_*-\delta/2$, $r_0-1=-\delta/(1+2q')$; hence $\tfrac12(r_0-1-\log r_0)\sigma(q)^2\to4/5$. Tests with both errors at most $1/4$ require
\begin{equation}
 N\ \ge\ (5/8)\,\sigma(q)^2[1+o(1)].                     \label{eq:const}
\end{equation}
This constant uses the latent upper bound on information. No optimal leading constant for the noisy port is asserted.

An explicit interval illustrates Theorem~\ref{th:confidence}. Fix a sampling time $t>0$, assume cooling and the known nonnegative branch, and let $V(q)=\Gamma_q(t,t)=V(0)+\beta q$ with $\beta=\gamma f(t)^2>0$. From $N$ independent centered draws put $\widehat V=N^{-1}\sum_i Y_i(t)^2$. The pivot $N\widehat V/V(q)$ has the $\chi^2_N$ distribution. At error level $\alpha$ an exact variance interval has endpoints
\[
 \frac{N\widehat V}{\chi^2_{N,1-\alpha/2}},\qquad
 \frac{N\widehat V}{\chi^2_{N,\alpha/2}},
\]
where subscripts denote quantiles. Invert $V$ and intersect with $[0,q_*)$ to get the confidence set for $q$, then take its image under the nondecreasing $\sigma$. If the set extends to $q_*$ from below, its entropy supremum is infinite. Truncating that supremum at a finite physical-looking cutoff does not preserve coverage over the original parameter space.

\subsection{Finite grids and conditioning}
For $T_0=2$, $T_1=1$, take equally spaced observations at intervals $0.02$ from zero to $L$. If $\Sigma_0$ is the reference grid covariance and $f=(f(t_i))_i$, the grid covariance at $q$ is $\Sigma_0+qff\trans$. Put $J_0=f\trans\Sigma_0^{-1}f$. The grid information in one preparation is exactly $\frac12[J_0/(1+qJ_0)]^2$ by the Gaussian score and rank-one inversion. Table~\ref{tab:grid} shows representative computed values. The values on the last two finite grids agree to the precision shown. They neither compute the continuous-path Fisher information nor establish attainment of the latent ceiling.
\begin{table}[H]\centering\small
\caption{Fisher information about $q$ in one unforced three-state cooling episode at $q=8$, rounded. The grid-independent latent ceiling is $2/17^2\approx6.92\times10^{-3}$.}\label{tab:grid}
\begin{tabular}{rrrr}\toprule
$L$ & Times & $J_0$ & Grid information\\\midrule
2  & 101  & 0.01401171 & $7.93724\times 10^{-5}$\\
5  & 251  & 0.01442348 & $8.36100\times 10^{-5}$\\
10 & 501  & 0.01442377 & $8.36131\times 10^{-5}$\\
20 & 1001 & 0.01442377 & $8.36131\times 10^{-5}$\\\bottomrule
\end{tabular}
\end{table}

As a separate numerical check, at $\delta=0.001$ the first entropy is approximately $32095.7$, the second entropy divided by the first is $2.000124$, and the latent KL ceiling times the first entropy squared is $0.799920$. On the $L=10$ grid the actual KL is approximately $1.03\times 10^{-11}$, below the latent ceiling of $7.77\times 10^{-10}$. These values check the asymptotics in \eqref{eq:const}, not the attainability of its constant. In the stationary physical family at $q=8.47213$, about $6\times10^{-6}$ below $q_*$, the drift spectral norm is about $4786$, while the smallest and largest relaxation rates have not changed. Fixed relaxation spectrum is not a bound on force coefficients.

Figure~\ref{fig:tests} follows the same testing pair towards the pole. The first panel distinguishes the actual finite-grid divergence from the latent upper bound. The latter, not the grid divergence, bounds what even an infinite record can achieve.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/boundary-testing.pdf}
\caption{Eight pairs $q=q_*-\delta$, $q'=q_*-\delta/2$ in the three-state example. (A) Relative entropy on the $501$-time port grid ($T_0=2$, $T_1=1$, $L=10$) and its latent ceiling, both with the law at $q$ relative to the law at $q'$. (B) The latent-KL lower bound $1/(2D_{\mathrm{KL,latent}})$ on the number of independent episodes needed for both testing errors to be at most $1/4$, divided by $\sigma(q)^2$. The pole is approached to the right. The dashed line is the limiting lower-bound constant, not an achieved sample size.}
\label{fig:tests}
\end{figure}

A second control concerns conditioning of the inverse. For six seeded symmetric references with sizes $(n,m)=(3,1),(4,1),(5,1),(6,2),(7,2),(8,3)$, the two-time covariance formula was checked against direct physical propagation at four time pairs. A separate inversion check formed $\mathcal E_{\rm grid}=\mathcal O\Delta\mathcal O\trans$ on $3n$ geometrically spaced times from $0.002$ to $1.5$ and recovered $\Delta$ from that matrix. The largest covariance discrepancy in Frobenius norm was below $8\times 10^{-16}$ and the largest relative reconstruction discrepancy below $9\times 10^{-15}$ in these trials with exact model covariances computed in floating point. Yet the sampling matrix had condition number above $7200$ for $(5,1)$. The inverse is algebraically exact. These calculations are not recovery trials from noisy empirical covariances.

\section{When every one-time marginal misses the deformation}\label{sec:five}
The following example shows that the distinction between measuring $Y_t$ in separate samples and measuring $(Y_t,Y_s)$ on paired paths can persist for an entire family of deterministic schedules. It does not rely on a failure of ordinary observability.

\begin{proposition}\label{th:five}
Let $K=\diag(1,2,3,4,5)$, $b=(1,1,1,1,1)\trans/\sqrt5$, and set
\begin{equation}
 E=\begin{pmatrix}
 0&0&-1&2&-1\\
 0&2&-2&-2&2\\
 -1&-2&6&-2&-1\\
 2&-2&-2&2&0\\
 -1&2&-1&0&0
 \end{pmatrix}.                                            \label{eq:E5}
\end{equation}
For all sufficiently small $\theta\ne0$, the models $\Delta=\theta E$ are minimal and dissipative. Each has the reference one-time port marginals at all times in the unforced experiment, for every positive deterministic global temperature schedule of bounded variation, when prepared at stationarity at the initial temperature. For a single nonzero temperature step their two-time port laws differ from the reference.
\end{proposition}
\begin{proof}
The controllability matrix of $(K,b)$ is a nonsingular Vandermonde matrix up to row scaling. Symmetry gives observability. The ordinary row sums and the row sums weighted by $(1,2,3,4,5)$ in \eqref{eq:E5} vanish, giving $Eb=EKb=0$. The diffusion condition holds near zero by continuity, and Proposition~\ref{th:class} gives positive entropy for nonzero $\theta$ there. With $u=e^{-t}$ and $v=e^{-s}$, direct polynomial multiplication gives
\begin{equation}
 F(t)EF(s)\trans=-\frac{uv}{5}(u-1)^2(u-v)^2(v-1)^2 .      \label{eq:poly}
\end{equation}
Indeed the bilinear form before division by five is $(u,u^2,u^3,u^4,u^5)E(v,v^2,v^3,v^4,v^5)\trans$. Its factorization vanishes on the diagonal but not at distinct strictly positive times. Formula~\eqref{eq:excess} proves the single-step assertions.

Keep the preparation temperature $T(0-)$ fixed and use the right-continuous representative of the schedule $T$: changing its values at individual discontinuities does not affect the time integral below. The covariance at $s$ in reference coordinates with diffusion $T(r)D$ is
\[
 P(s)=T(0-)e^{-Ks}Ce^{-Ks}
      +2\int_0^s T(r)e^{-K(s-r)}D e^{-K(s-r)}\dd r.
\]
As a function of $r$, the derivative of $e^{-K(s-r)}Ce^{-K(s-r)}$ equals $2e^{-K(s-r)}D e^{-K(s-r)}$. Integration by parts for a bounded-variation schedule therefore gives
\[
 P(s)=T(s) C-\int_{[0,s]}e^{-K(s-r)}C e^{-K(s-r)}\dd T(r).
\]
The Stieltjes integral includes an initial jump as an atom at zero. Multiply by $B\trans e^{-K(t-s)}$ and $B$ for $t\ge s$. The $T(s)$ terms are common because $CB=K^{-1}B$. Subtracting the reference yields, for either order of times,
\[
 \Gamma_\Delta^T(t,s)-\Gamma_0^T(t,s)=
 -\int_{[0,\min(t,s)]} F(t-r)\Delta F(s-r)\trans\dd T(r),
\]
where the superscript denotes the schedule. Equation~\eqref{eq:poly} makes this vanish at $s=t$. These unforced marginals are centered Gaussian, so equality of their scalar variances gives equality in distribution.
\end{proof}
For instance at $\theta=0.2/\|\tfrac12(KE+EK)\|_2\simeq0.008624$, the entropy is about $0.012573$. For a cooling step from $T_0=2$ to $T_1=1$ the covariance difference at times $0.2,0.8$ is about $-8.6271\times 10^{-7}$, although the variance difference vanishes identically. This example makes no assertion that five is the smallest possible dimension for this stronger blindness. Ensemble observability~\cite{Zeng} explains why identical-time tensor measurements may have a null space that cross-time measurements do not.

Figure~\ref{fig:diagonal} compares the two exact kernels. The temperature change alters even the reference variance. What disappears on the diagonal in the second example is the difference between models, not the response to temperature itself.

\begin{figure}[H]
\centering\includegraphics[width=\linewidth]{figures/diagonal-blindness.pdf}
\caption{Magnitudes of single-step excess covariance, normalized by $|\gamma q|$ in (A) and $|\gamma\theta|$ in (B). Separate color scales show the analytic kernels in \eqref{eq:ft} and \eqref{eq:poly}, not sampled paths. On the dashed diagonal, the first kernel is nonzero at positive times and the second vanishes exactly. The circle marks $(t,s)=(0.2,0.8)$ in the five-state example.}
\label{fig:diagonal}
\end{figure}

\section{Scope of the inference}
The intervention assumes calibrated uniform access to all baths at fixed drift and mobility. Stationary force-only data and a post-step record have different laws and different information. The arbitrary-schedule result concerns only the unforced one-time marginals of a specific example, not an information ceiling for a multiple-step protocol. The ceiling requires an unrecorded stationary preparation, a single cooling step, independent preparations across episodes and the specified port access. Recording a prehistory, changing the drift with temperature, forcing hidden coordinates or resetting the hidden state changes that experiment. Unknown order, other time-reversal parities, arbitrary nonlinear hidden dynamics, colored baths and model error are not addressed. Nonlinear {\em observed-port force feedback} through a known linear hidden network is a separate, covered case.

The resource counted in Theorem~\ref{th:episodes} is the number of independent episodes on a known ray and local shell. Neither equilibration time nor the work to maintain nonconservative forces or control bath temperatures is included. The limit does not keep hidden gains or conditioning bounded and is not a finite apparatus with infinite dissipation. Sparse reverse jumps provide a different difficulty for entropy estimation~\cite{BNF}. Here every comparison concerns continuous Gaussian observations. It is the coexistence of nonsingular limiting output-channel inputs and a singular entropy target, rather than a missing observed jump, that makes uniformly finite upper bounds fail.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed research and validation methods, and oversaw the work. Generative AI assisted with mathematical derivations and literature analysis. Astra 6.2 assisted with manuscript preparation, figures and computational checks. The specific AI model used in the earlier research is not established. Some parts of this contribution, but not all, have been checked and understood by a human. The results are presented with written proofs. No complete human proof verification or formalization is claimed.


\begin{thebibliography}{99}\fontsize{9.4}{10.7}\selectfont\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\bibitem{vdSW} A.~J. van der Schaft and J.~C. Willems, A new procedure for stochastic realization of spectral density matrices, \emph{SIAM J. Control Optim.} \textbf{22} (1984), 845--855. \href{https://doi.org/10.1137/0322053}{doi:10.1137/0322053}.
\bibitem{sym} A.~J. van der Schaft and J.~C. Willems, Stochastic realization of spectral density matrices which may possess symmetries, \emph{Proc. 23rd IEEE Conf. Decision and Control} (1984), 1484--1487. \href{https://homes.esat.kuleuven.be/~sistawww/smc/jwillems/Articles/ConferenceArticles/1984/4.pdf}{Proceedings paper}.
\bibitem{GL} C.~Godr\`eche and J.-M. Luck, Characterising the nonequilibrium stationary states of Ornstein--Uhlenbeck processes, \emph{J. Phys. A} \textbf{52} (2019), 035002. \href{https://arxiv.org/abs/1807.00694}{arXiv:1807.00694}.
\bibitem{HS} T.~Harada and S.-i.~Sasa, Energy dissipation and violation of the fluctuation-response relation in nonequilibrium Langevin systems, \emph{Phys. Rev. E} \textbf{73} (2006), 026131. \href{https://doi.org/10.1103/PhysRevE.73.026131}{doi:10.1103/PhysRevE.73.026131}.
\bibitem{Lucente} D.~Lucente, A.~Baldassarri, A.~Puglisi, A.~Vulpiani and M.~Viale, Inference in non-equilibrium systems from incomplete information: the case of linear systems and its pitfalls (2022). \href{https://arxiv.org/abs/2205.08961}{arXiv:2205.08961}.
\bibitem{Busiello} D.~M. Busiello, M.~Ciarchi and I.~Di Terlizzi, Unraveling active baths through their hidden degrees of freedom, \emph{Phys. Rev. Research} \textbf{6} (2024), 013190. \href{https://doi.org/10.1103/PhysRevResearch.6.013190}{doi:10.1103/PhysRevResearch.6.013190}.
\bibitem{Pal} S.~K. Pal and S.~Gupta, Non-reciprocally interacting Ornstein--Uhlenbeck processes: Exceptional points, anomalous relaxation, pseudo-equilibrium and boundary refrigeration (2026). \href{https://arxiv.org/abs/2609.05391}{arXiv:2609.05391}.
\bibitem{RalsinGeometry} L.~Ralsin, The geometry of thermodynamic equilibrium: Exact limits of experimental certification in linear Langevin systems, author-attributed preprint dated 26 November 2026. \href{https://www.academia.edu/182073577/The_geometry_of_thermodynamic_equilibrium_Exact_limits_of_experimental_certification_in_linear_Langevin_systems}{Author manuscript}.
\bibitem{RalsinFDR} L.~Ralsin, Which hidden nonreciprocity can a fluctuation--dissipation test detect?, author-attributed preprint dated 27 November 2026. \href{https://www.academia.edu/182118051/Which_hidden_nonreciprocity_can_a_fluctuation_dissipation_test_detect}{Author manuscript}.
\bibitem{Falasco} G.~Falasco and M.~Baiesi, Temperature response in nonequilibrium stochastic systems, \emph{EPL} \textbf{113} (2016), 20005. \href{https://arxiv.org/abs/1509.03139}{arXiv:1509.03139}.
\bibitem{GC} R.~L. Goodrich and P.~E. Caines, Linear system identification from nonstationary cross-sectional data, \emph{IEEE Trans. Automat. Control} \textbf{24} (1979), 403--411. \href{https://doi.org/10.1109/TAC.1979.1102037}{doi:10.1109/TAC.1979.1102037}. See also P.~E. Caines, \emph{Linear Stochastic Systems}, \href{https://doi.org/10.1137/1.9781611974713.ch9}{Chapter 9}.
\bibitem{Zeng} S.~Zeng, S.~Waldherr, C.~Ebenbauer and F.~Allg\"ower, Ensemble observability of linear systems (2015). \href{https://arxiv.org/abs/1507.01841}{arXiv:1507.01841}.
\bibitem{Hennig} C.~Hennig, Parameters not empirically identifiable or distinguishable, including correlation between Gaussian observations, \emph{Statistical Papers} \textbf{65} (2024), 771--794. \href{https://doi.org/10.1007/s00362-023-01414-3}{doi:10.1007/s00362-023-01414-3}.
\bibitem{CT} T.~M. Cover and J.~A. Thomas, \emph{Elements of Information Theory}, 2nd ed., Wiley, 2006, Chapter 2.
\bibitem{GH} L.~J. Gleser and J.~T. Hwang, The nonexistence of $100(1-\alpha)\%$ confidence sets of finite expected diameter in errors-in-variables and related models, \emph{Ann. Statist.} \textbf{15} (1987), 1351--1362. \href{https://doi.org/10.1214/aos/1176350597}{doi:10.1214/aos/1176350597}.
\bibitem{Dufour} J.-M. Dufour, Some impossibility theorems in econometrics with applications to structural and dynamic models, \emph{Econometrica} \textbf{65} (1997), 1365--1388. \href{https://jeanmariedufour.github.io/Dufour_1994_ImpossibilityTheorems_W.pdf}{Author manuscript}.
\bibitem{BNF} M.~Baiesi, T.~Nishiyama and G.~Falasco, Effective estimation of entropy production with lacking data, \emph{Commun. Phys.} \textbf{7} (2024), 264. \href{https://arxiv.org/abs/2305.04657}{arXiv:2305.04657}.
\end{thebibliography}
\end{document}